\documentclass[11pt]{article}
\usepackage[margin=0.95in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=blue,citecolor=blue]{hyperref}
\newcommand{\ex}{\operatorname{ex}}
\newcommand{\EE}{\mathbb E}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\title{\vspace{-1.5em}A lower-bound construction for the cube\\
\large Small replacement graphs and an additive obstruction}
\author{}
\date{5 September 2026}
\hypersetup{pdftitle={A lower-bound construction for the cube},pdfauthor={No One, Yet}}
\begin{document}
\maketitle

\noindent\textbf{AI-generated working draft.} ChatGPT generated the proposed proof and the write-up. No human has reviewed the proof.\par
\par\medskip{\small\noindent\textbf{Offered by Jonathan A. Noel, University of Victoria.} I am giving this draft away under \href{https://creativecommons.org/publicdomain/zero/1.0/}{\underline{CC0}}. If you check, develop and write up the proof, you are welcome to publish the resulting paper under your own names. A personal acknowledgement to me is optional. Please visit \href{https://proofsandpeople.org/\#P000003}{\underline{Proofs and People project P000003}} to join the team or volunteer to coordinate it.\par}\medskip

\begin{abstract}
Replacing vertices of a $C_4$-free polarity graph by independent sets of
size two and three, with seven-edge hexagon-free graphs between pairs
of three-element sets, gives
\[
 \ex(N,Q_3)\geq (c_*-o(1))N^{3/2},\qquad
 c_* = \sqrt{\frac{40\sqrt{10}-112}{27}}
      =0.732603333799\ldots.
\]
This improves the coefficient supplied by using a polarity graph directly
or by uniformly doubling it. It does not improve the exponent $3/2$.
The construction is proved here; its novelty or optimality among known
constructions is not asserted. A separate elementary argument shows that
cube-free bipartite Cayley graphs over finite abelian groups have degree
$O(\sqrt N)$, ruling out a growing-factor improvement within that class.
\end{abstract}

\section{How the collision analysis suggests a construction}

The cube is the graph on $a_1,\ldots,a_4,b_1,\ldots,b_4$ with edges
$a_ib_j$ for $i\ne j$. In the earlier upper-bound analysis, squares in
an auxiliary graph could fail to give a cube because their original
vertices coincided. Here we deliberately organize such coincidences.

Take a simple $C_4$-free graph $H$, which need not be bipartite. Replace
each vertex $v$ by an independent set $X_v$ of size two or three. There
are no edges between $X_u$ and $X_v$ unless $uv\in E(H)$. For a base edge,
choose its replacement as follows:
\[
\begin{array}{c|c|c}
(|X_u|,|X_v|)&\text{replacement}&\text{edges}\\\hline
(2,2)&K_{2,2}&4\\
(2,3)\text{ or }(3,2)&K_{2,3}\text{ or its transpose}&6\\
(3,3)&K_{3,3}\text{ minus two edges at one vertex}&7
\end{array}
\]
One possible last replacement has bipartite adjacency matrix
\[
 J=\begin{pmatrix}1&1&1\\1&1&1\\1&0&0\end{pmatrix}.
\]
It is $C_6$-free: its third row has degree one, whereas a six-cycle in a
$3$-by-$3$ graph would use every vertex. The orientation and labels of
this replacement may be chosen independently for each base edge.

\begin{lemma}[A cube must put a hexagon inside a replacement]\label{lem:projection}
Let $H$ be a simple $C_4$-free graph. Suppose a graph $G$ is partitioned
into independent sets $(X_v)_{v\in V(H)}$ of size at most three, and
edges of $G$ occur only between sets corresponding to edges of $H$.
If $G$ contains a cube, there are two three-element sets $X_u,X_w$
such that $G[X_u,X_w]$ contains a six-cycle.
\end{lemma}

\begin{proof}
Project a putative cube to $H$ and write $f$ for the projection. If $f$
is injective on each cube class, the four vertices of any cube face
have distinct images: same-class vertices have distinct images, and
opposite-class vertices in that face are adjacent and therefore cannot
share an independent set. That gives a $C_4$ in $H$.

Thus, after relabelling and possibly interchanging the cube classes,
$f(a_1)=f(a_2)=u$. Since a fiber has size at most three, some other
$a_i$, say $a_3$, has image $v\ne u$.
The three vertices $b_1,b_2,b_4$ have images adjacent to both $u,v$:
their adjacency to $v$ comes from $a_3$, and their adjacency to $u$
comes from $a_1$ or $a_2$. A $C_4$-free graph has at most one common
neighbor for two distinct vertices. Hence
\[
 f(b_1)=f(b_2)=f(b_4)=w.
\]
The remaining vertex $b_3$ has image $z\ne w$, since the fiber of $w$
already has size three. Now $a_1,a_2,a_4$ all have images adjacent to
both $w,z$. The same common-neighbor argument gives
\[
 f(a_1)=f(a_2)=f(a_4)=u.
\]
The cube edges between the triples with index set $\{1,2,4\}$ form
$K_{3,3}$ minus a perfect matching, namely a six-cycle, between $X_u$
and $X_w$.
\end{proof}

\begin{corollary}\label{cor:safe}
The replacement construction above is cube-free, for every choice of
which vertices receive two or three replacements.
\end{corollary}

Uniform doubling is the special case with no three-element sets. In
particular, doubling any $C_4$-free graph is cube-free, even when the
base graph contains triangles. Replacing every vertex by three twins
and every edge by all nine edges does not work: a base path of length
three already supports the required cube projection.

\section{The edge count and its optimization}

Let $h=v(H)$, $m=e(H)$, and let $S\subseteq V(H)$ be the vertices
receiving three-element sets. If $|S|=t$, then
\[
 N=v(G)=2h+t,
 \qquad
 e(G)=4m+2\sum_{v\in S}d_H(v)-e_H(S).                 \tag{1}
\]
Indeed, relative to the baseline four edges, an edge with one endpoint
in $S$ gains two edges, and an edge with both endpoints in $S$ gains
three edges.

Choose $S$ uniformly among all $t$-element subsets. Its size, and hence
$N$, are deterministic. Taking expectations in (1) yields
\[
 \EE e(G)
 =m\left(4+\frac{4t}{h}-\frac{t(t-1)}{h(h-1)}\right)
 =m\left(4+\frac{t(4h-t-3)}{h(h-1)}\right).          \tag{2}
\]
Therefore some $S$ gives at least this many edges.

Use the Erd\H{o}s--R\'enyi orthogonal polarity graph of order $q$ as
$H$. It has
\[
 h=q^2+q+1,\qquad m=\frac12q(q+1)^2,
\]
and is $C_4$-free; these facts and the projective definition are recorded
in \cite{PTT}. In particular $m=(1/2+o(1))h^{3/2}$.

If $t/h\to x\in[0,1]$, equations (1)--(2) give
\[
 e(G)\geq(c(x)-o(1))N^{3/2},\qquad
 c(x)=\frac{4+4x-x^2}{2(2+x)^{3/2}}.                 \tag{3}
\]
The sign of $c'(x)$ is the sign of
$2-6x-\tfrac12x^2$. Its unique zero in $[0,1]$ is
\[
 x_*=2\sqrt{10}-6=0.324555320336\ldots.
\]
Substitution gives the following conclusion.

\begin{theorem}\label{thm:lower}
For $N\to\infty$,
\[
 \boxed{\ex(N,Q_3)\geq
 \left(\sqrt{\frac{40\sqrt{10}-112}{27}}-o(1)\right)N^{3/2}.}
\]
The coefficient is $0.732603333799\ldots$.
\end{theorem}

The construction directly gives the claim at
$N_q=2(q^2+q+1)+\lfloor x_*(q^2+q+1)\rfloor$. For arbitrary large
$N$, choose a prime $q$ with $N_q\leq N$ and $N_q=(1-o(1))N$, and
add isolated vertices. The existence of such primes follows from the
prime number theorem.

For a simpler expression, use $x=1/3$, obtaining
\[
 \ex(N,Q_3)\geq
 \left(\frac{47}{14\sqrt{21}}-o(1)\right)N^{3/2}.
\]
This coefficient is $0.7325886315\ldots$, almost the optimized value.

\begin{center}
\begin{tabular}{lc}
\toprule
Construction & Coefficient of $N^{3/2}$\\
\midrule
Polarity graph directly & $1/2=0.5$\\
Uniform doubling & $1/\sqrt2=0.707106\ldots$\\
One-third three-element sets & $47/(14\sqrt{21})=0.732588\ldots$\\
Optimized two/three mixture & $c_*=0.732603\ldots$\\
\bottomrule
\end{tabular}
\end{center}

\begin{remark}[Scope and literature status]
Theorem \ref{thm:lower} improves these elementary lower-bound
coefficients. It is not an improvement to the exponent $3/2$, and this
note does not claim a new best published coefficient. Janzer--Sudakov
\cite{JS} state the known lower bound as $\Omega(N^{3/2})$ coming from
$C_4$-free graphs. The sources checked did not locate the precise mixed
replacement construction above, but that search does not establish
novelty.
\end{remark}

\section{Why a broad additive construction cannot beat the exponent}

There is also a rigorous obstruction to a natural family of attempts.
Let $V$ be any finite abelian group, written additively, and let
$S\subseteq V$. The associated bipartite Cayley graph has two disjoint
copies of $V$, with $a$ on the left adjacent to $b$ on the right when
$b-a\in S$. It has $2|V|$ vertices and $|V||S|$ edges.

\begin{proposition}\label{prop:cayley}
If this graph is cube-free, then
\[
 \binom{|S|}{2}\leq2|V|.
\]
In particular $|S|\leq2\sqrt{|V|}+O(1)$ and, with $N=2|V|$,
\[
 e(G)\leq(1/\sqrt2+o(1))N^{3/2}.
\]
Thus this family cannot give an exponent or unbounded-factor improvement
over $N^{3/2}$.
\end{proposition}

\begin{proof}
Suppose there are three distinct unordered pairs of distinct elements
\[
 \{p_i,q_i\}\subseteq S,\qquad p_i+q_i=t,
 \qquad i=1,2,3.
\]
Distinct pairs with the same sum are disjoint. Set
\[
\begin{split}
 A_0&=\{0,\ p_1+p_2-t,\ p_1+p_3-t,\ p_2+p_3-t\},\\
 B_0&=\{p_1,\ p_2,\ p_3,\ p_1+p_2+p_3-t\}.
\end{split}
\]
Both sets have size four. For example, $p_i+p_j-t=0$ would give
$p_i=q_j$, and equality of two such sums would give equality of two
$p_i$'s. The analogous observations handle $B_0$.

The following matrix lists twelve differences between these vertices;
the omitted diagonal of a suitable ordering is denoted by a dash.
With the displayed order of $A_0,B_0$ above, the differences include
\[
 \begin{pmatrix}
 p_1&p_2&p_3&-\\
 q_2&q_1&-&p_3\\
 q_3&-&q_1&p_2\\
 -&q_3&q_2&p_1
 \end{pmatrix}.
\]
Every displayed entry lies in $S$, so these eight vertices contain
$K_{4,4}$ minus a perfect matching: a cube.

Thus each group element is the sum of at most two unordered pairs of
distinct elements of $S$. Counting all such pairs proves the claim.
\end{proof}

This obstruction applies to arbitrary choices of $S$, including unions
of algebraic curves or carefully chosen additive sets. Restricting the
connection set alone cannot evade it. It does not apply to all algebraic
graphs, to nonabelian Cayley graphs, or to general incidence geometries.

\section{What still prevents an exponent improvement}

Several further construction directions were examined without producing
an exponent improvement.
\begin{itemize}
\item A triple-packing condition that gives each triple of points at
most one common neighbor forces $K_{2,3}$-freeness in the transposed
incidence graph. The K\H{o}v\'ari--S\'os--Tur\'an bound then already
limits a balanced host to $O(N^{3/2})$ edges. Uniqueness is too strong.
\item Pasting dense cube-free pieces along separators of size at most
two preserves cube-freeness because the cube is three-connected. With
pieces otherwise disjoint and each piece having $O(v^{3/2})$ edges,
this only reproduces the same exponent; it does not supply the required
extensive overlap.
\item Iterating uniform doubling fails. A square in the first doubled
graph becomes a $K_{4,4}$ after doubling again.
\item Enlarging replacement sets introduces new cube projections in
which all four vertices of one cube class lie in one set. Controlling
these requires additional restrictions on the collection of triples
that can have common neighbors outside that set. Merely requiring
each individual replacement to be cube-free is insufficient.
\end{itemize}
An improvement by a factor tending to infinity remains unproved. The
construction above succeeds by allowing many squares while arranging
their coordinate collisions so that a cube would demand a forbidden
hexagon inside one small replacement graph.

\section{Reproducible checks}

The accompanying verifier checks the finite projection lemma by
enumerating partitions of the eight cube vertices into independent
fibers of size at most three. It also enumerates the $3$-by-$3$ bipartite
graphs, constructs small polarity examples with the prescribed
replacements, and checks cube-freeness independently using common
neighborhoods and distinct representatives. These finite checks support
the implementation and counting; the uniform claims follow from the
proofs above.

The partition check examines $2780$ partitions with fibers of size at
most three, of which $325$ have independent fibers and $8$ have
$C_4$-free quotients. All eight force the hexagon in Lemma
\ref{lem:projection}. The $512$ bipartite $3$-by-$3$ graphs confirm
that seven is the maximum number of edges without a six-cycle.
The constructed examples and independent cube tests are:
\[
\begin{array}{c|r|r|r}
q&v(G)&e(G)&\text{four-sets checked}\\\hline
2&16&48&1820\\
3&30&127&27405\\
5&72&475&1028790
\end{array}
\]
All three graphs are cube-free. These small examples include finite-size
terms and do not by themselves establish the asymptotic coefficient.


\begin{thebibliography}{9}\small
\bibitem{PTT}
X. Peng, M. Tait and C. Timmons,
\emph{On the chromatic number of the Erd\H{o}s--R\'enyi orthogonal
polarity graph}, Electronic Journal of Combinatorics 22(2), P2.21 (2015).
\href{https://arxiv.org/abs/1408.4065}{arXiv:1408.4065}.

\bibitem{JS}
O. Janzer and B. Sudakov,
\emph{On the Tur\'an number of the hypercube},
Forum of Mathematics, Sigma 12 (2024), e38.
\href{https://arxiv.org/abs/2211.02015}{arXiv:2211.02015}.
\end{thebibliography}
\end{document}